\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{lmodern}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Deterministic O(log k log log k) Directed Multicut for Planar, Bounded-Genus, and Minor-Free Digraphs},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Rounding the directed multicut distance relaxation},
  pdfkeywords={directed multicut, flow-cut gap, graph minors, Euler genus}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\cost}[2]{\mathcal{L}_{#1}(#2)}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\LP}{\operatorname{LP}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dist}[2]{d_{#1}^{#2}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Deterministic O(log k log log k) Directed Multicut for Planar, Bounded-Genus, and Minor-Free Digraphs}
\author{Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
A directed separator path can have arbitrarily many vertices even when the
distance LP assigns it length zero. Paying separately at every possible
meeting point would make the rounding bound depend on the graph size.
For directed arc multicut with nonnegative costs and a nonempty list of
$k$ ordered demands, we round every feasible LP solution within a factor
of $O(\log k\log\log k)$ whenever the underlying graph excludes a fixed
undirected minor. The hidden constant depends only on that minor.
The algorithm is deterministic, runs in polynomial time and needs no
structural decomposition. The factor bounds both the approximation ratio
and the gap between minimum multicut and maximum total fractional flow.
For Euler genus $\gamma$ it grows linearly in $\gamma+1$. For fixed genus
no embedding is needed; given one, the running time is polynomial in the
input size and genus jointly. Two ordered cuts on a short directed path
need at most $k$ positions, one per source before ties are merged.
Alternating distance layers confine each surviving demand path to five
consecutive layers, where each separator root path splits into at most
five short directed runs.
\end{abstract}

\section{Introduction}\label{sec:intro}

Directed multicut asks for a minimum-cost set of arcs whose removal destroys
every path from $s_i$ to $t_i$ for each of $k$ ordered pairs. Suppose a
separator is a directed path on $n$ vertices. From the first vertex a
source can reach cheaply, it can travel forward but not necessarily back.
If the path is short, every route from that vertex or a later one to the
paired sink must be long. This argument works in any digraph. Minor exclusion
lets us balance sources with few root paths and exceptional vertices.

For integers $q\ge 0$ let $H(q)=\lceil\log_2(q+1)\rceil$ and $B(q)=H(H(q))$.
The rounding problem has nonnegative arc costs $c_e$, a list of $k\ge1$
demands and feasible lengths $x\ge0$: every directed demand path has length
at least one. We write $c(C)=\sum_{e\in C}c_e$ and
$\cost{x}{F}=\sum_{e\in F}c_e x_e$.

\begin{theorem}[Surface rounding]\label{thm:surface}
Let the underlying undirected graph of a digraph $G=(V,E)$ have Euler genus
at most $\gamma$. For $k\ge 1$ demands and every feasible $x$, a deterministic
algorithm finds a directed multicut $C$ with
\begin{equation}\label{eq:surface}
 c(C)\le \bigl[12+1200(2\gamma+3)H(k)B(k)\bigr]\sum_{e\in E} c_e x_e .
\end{equation}
For each fixed $\gamma$ the algorithm runs in polynomial time without an
embedding. Given a surface embedding of Euler genus at most $\gamma$, the
running time is polynomial in the input size and $\gamma$ jointly.
\end{theorem}

\begin{corollary}\label{cor:planar}
On planar digraphs the approximation ratio and the flow-cut gap are both at
most $12+3600H(k)B(k)=O(\log k\log\log k)$, with no dependence on
$n=|V|$. The analogous bound is $O((\gamma+1)\log k\log\log k)$ for Euler
genus $\gamma$, including orientable genus $g$ with $\gamma=2g$ and
nonorientable surfaces with $\gamma$ crosscaps.
\end{corollary}

\secref{sec:minor} gives the corresponding $O_H(\log k\log\log k)$ bound
when the underlying graph excludes a fixed undirected minor $H$. Here the
subscript denotes dependence on the excluded graph, whereas $H(q)$ always
denotes the integer function above. \secref{sec:refine} replaces $k$ by the
smaller number of distinct sources and distinct sinks, or, at the cost of
a factor two, by the size of any maximal matching of the bipartite demand graph.

\subsection{The relaxation and the meaning of the gap}

Graphs are finite. Each arc has its own identifier, tail and head; $uv$
denotes one such arc, even in parallel. Pairs may repeat and a source may
also be a sink. Loops are immaterial. Only for topology and minors do we
forget directions and coalesce edges. Components are weak unless specified.
Paths include both endpoints; a singleton has zero arcs. Thus a self-demand
is infeasible, whereas for an empty list we return the empty cut. Unreachable
pairs have distance $+\infty$ and require no purchase.

Let $\mathcal P_i$ be the simple directed $s_i$--$t_i$ paths. The distance
linear program and its dual are
\[
\begin{array}{rll}
 \OPT_{\LP}=\min & \displaystyle\sum_{e\in E} c_e x_e
   & x\ge0,\quad \displaystyle\sum_{e\in P}x_e\ge1
         \quad(i,\ P\in\mathcal P_i),\\[5pt]
 \max & \displaystyle\sum_i\sum_{P\in\mathcal P_i}z_{iP}
   & z\ge0,\quad \displaystyle\sum_{i,P:\,e\in P}z_{iP}\le c_e
         \quad(e\in E).
\end{array}
\]
The dual maximizes total fractional path flow with shared capacities, not a
concurrent flow with prescribed proportions. Nonnegative lengths allow cycle
erasure. Thus feasibility is exactly $d_x(s_i,t_i)\ge 1$, where $d_x$ denotes
distance in the original digraph. We write $\dist{x}{D}$ when using a
subgraph $D$, and take the minimum over the endpoints for distances between
sets, with minimum over the empty set equal to $+\infty$.

The path inequalities admit a compact formulation via potentials
$0\le p_{iv}\le1$ with $p_{is_i}=0$,
$p_{it_i}=1$ and $p_{iv}-p_{iu}\le x_{uv}$ on every arc $uv$. Telescoping
along a path gives its inequality. Conversely, feasible lengths induce
such potentials by $p_{iv}=\min\{1,d_x(s_i,v)\}$. By finite LP duality the
packing value is $\OPT_{\LP}$. Every cut indicator is feasible, so rounding
an optimal solution gives an approximation guarantee. It also bounds the
integral optimum divided by the packing value when positive. At value zero
the algorithm finds a zero-cost multicut. Running times are in the bit model
for rational input and include solving this polynomial-size LP in polynomial
time when $x$ is not supplied.

\subsection{Context and comparison}

For undirected networks, Klein, Plotkin and Rao~\cite{KPR} related excluded
minors to decompositions of small diameter in the original metric. Garg,
Vazirani and Yannakakis~\cite{GVY} bounded multicut by $O(\log k)$ times
the maximum total flow. Asymmetry enters both the semidefinite relaxation
for directed sparsest cut~\cite{ACMM} and quasimetric embeddings for graphs
of bounded treewidth~\cite{MSS}.
On planar digraphs Kawarabayashi and Sidiropoulos~\cite{KS} give an
$O(\log^2 n)$ multicut approximation. Their layered construction draws on
Thorup's planar reachability and distance oracles~\cite{Thorup}. Our surface
argument needs a separator in a tree determined by directed distances, rather
than the breadth-first layering of Dujmovi\'c, Morin and Wood~\cite{DMW}.

With singleton sets, the pattern in \secref{sec:ordered} is triangle-cast:
source $i$ must be separated from targets $j\le i$~\cite{CKKV}. Reversing
both index orders gives the demand graph in~\cite{CM}. Our rule uses one
threshold and its reflection, chosen by cost on sets of source positions.

For comparison, Theorems A and B of our expanded preprint~\cite{PW} bound
the planar LP gap by $O(\log n\log\log n)$ and the triangle-cast gap for
$m$ indices by $O(\log\log m)$. In Theorem 1.1 of either version, branching
and height both $b\ge2$ give a planar acyclic graph of treewidth three with
$k=(b^b-1)/(b-1)$ demands. The gap $b[1-(1-1/b)^b]$ has order $b$, or
$\log k/\log\log k$. None of these bounds is a premise here.

\subsection{Outline of the argument}

A meeting before the first cheap position forces a long prefix of the
demand path; a meeting at or beyond it forces a long suffix. Both give triangular
lists of separations. Positions depend on the original graph; the ordered
cuts recompute potentials in each induced child. An arc that drops out of
both children releases its budget even if we never cut it.

Alternating layers define a parent tree before any boundary cuts. Each
surviving path stays in one band. The factor $1200=5\cdot5\cdot48$ counts
bands per arc, runs per root path per band and the short-path charge.
Each child inherits at most half the source weight. On surfaces we recurse
within bands; for excluded minors the bands only price one global separator.
Sections~\ref{sec:ordered}\kern.65pt--\kern.65pt\ref{sec:round}
prove Theorem~\ref{thm:surface} independently of graph minor structure theory.

\section{Ordered cuts in arbitrary digraphs}\label{sec:ordered}

Only the order of the positions matters here. Let $D$ have arc costs
$c\ge0$, lengths $y\ge0$ and two lists of vertex sets
$A_1,\ldots,A_m$ and $B_1,\ldots,B_m$. Sets may be empty or overlap, subject
to the distance requirements
\begin{equation}\label{eq:ordered}
 \dist{y}{D}(A_i,B_j)\ge1\qquad (i\ge j).
\end{equation}
An ordered cut destroys all the connections in~\eqref{eq:ordered}.

\begin{lemma}[Ordered cut]\label{lem:ordered}
There is a deterministic polynomial-time ordered cut of cost at most
\begin{equation}\label{eq:ordered-cost}
 8B(m)\cost{y}{E(D)}.
\end{equation}
There is also a randomized rule independent of the costs that cuts each
arc $e$ with probability at most $8B(m)y_e$.
\end{lemma}

\subsection{The recursion and its coverage}

For $m=0$ the empty cut suffices. Otherwise $h=H(m)$ and $b=H(h)$ stay
fixed throughout. Each call has an index interval and an induced graph $D'$.
Restricting the sets to $V(D')$ cannot decrease distances. At the upper
median $p$ we separate upper sources from lower targets by the potential
\[
 U=\bigcup_{i\ge p} A_i,\qquad f(v)=\min\{1,\dist{y}{D'}(U,v)\},
\]
where indices are local to the interval. If $U$ is empty, $f\equiv1$.
The potential is zero on
$U$ and one on $\bigcup_{j\le p}B_j$. The directed triangle inequality gives
\begin{equation}\label{eq:gradient}
 f(v)-f(u)\le y_{uv}\qquad(uv\in E(D')).
\end{equation}
If $f(u)=1$ this is automatic, including when $u$ is unreachable.

For $0<\lambda<1/2$ the potential partitions the vertices into three zones:
\[
 \text{low }[0,\lambda],\qquad
 \text{middle }(\lambda,1-\lambda),\qquad
 \text{high }[1-\lambda,1].
\]
The cut consists of arcs going to a strictly higher zone. The low zone
inherits indices $>p$ and the high zone indices $<p$. Recursion stops on an
empty graph or index interval. Each child has at most half the indices, giving at most
$h$ nonempty levels.

Every surviving path has nonincreasing zones. If $i\ge p\ge j$, a path from
$A_i$ to $B_j$ would have to go from low to high. If $i\ge j>p$, it starts
low and stays low; if $p>i\ge j$, it ends high and must have stayed high.
Thus any surviving required connection passes in its entirety to a child.
Induction proves coverage for every choice of thresholds. In particular the
middle zone needs no child.

\subsection{Paying for a crossing when recursion stops}

An arc may survive many pivots. To avoid paying for each one, we compare
crossing with the event that neither child inherits the arc. Our law on
$[0,1/2]$ has $b$ equal bins numbered $0$ to $b-1$. Bin $r$ has mass
$2^r/(2^b-1)$, uniform within the bin. If $F$ and $\phi$
are the distribution function and density of $\lambda$, then almost everywhere
in bin $r$,
\begin{equation}\label{eq:density}
 \phi(z)=\frac{2b\,2^r}{2^b-1}\le 2b\bigl(F(z)+1/h\bigr).
\end{equation}
Indeed $F(z)\ge(2^r-1)/(2^b-1)$ and $2^b-1\ge h$.

For an arc $e=uv$ let $D_e$ be the event that the endpoints do not both lie
in a common extreme zone. This includes the case of two middle vertices:
the arc need not be cut to disappear from both subproblems. Let
$\alpha=f(u)$ and $\beta=f(v)$. If $\alpha\ge\beta$ the arc is never cut
here. Otherwise, up to endpoints of measure zero,
\[
 D_e=\{\lambda<z\},\qquad z=\min\{\beta,1-\alpha,1/2\}.
\]
An increase in zone requires $\lambda\in[\alpha,\beta)$ or
$\lambda\in[1-\beta,1-\alpha)$. Within the threshold range their union is
contained in $[0,z]$ and has length at most $2(\beta-\alpha)$. Integrating
the upper bound in~\eqref{eq:density}, using monotonicity of $F$ and
\eqref{eq:gradient}, gives in both cases
\begin{equation}\label{eq:local}
 \Pr(e\text{ cut here})\le 4b\, y_e\bigl(\Pr(D_e)+1/h\bigr).
\end{equation}
This estimate charges only a forward difference. An arbitrarily large
decrease in potential creates no cost.

\subsection{A deterministic threshold}

\begin{proof}[Proof of Lemma~\ref{lem:ordered}]
With $t$ levels remaining, initially $t=h$, the budget for an arc set $J$ is
\[
 \Phi_t(J)=4b(1+t/h)\cost{y}{J}.
\]
The score of a threshold is the cost of the arcs it cuts here plus
$\Phi_{t-1}(J_{\rm low})+\Phi_{t-1}(J_{\rm high})$, where the two arc sets
are internal to the indicated zones. Both count even if one child will have
no indices. With $q_e=\Pr(D_e)$,~\eqref{eq:local} bounds the expected score
attributable to $e$ by
\begin{align*}
 &4b\,c_e y_e\bigl[q_e+1/h+(1+(t-1)/h)(1-q_e)\bigr]\\
 &\hspace{15mm}=4b\,c_e y_e\bigl[1+t/h-(t-1)q_e/h\bigr].
\end{align*}
Since $t\ge1$ in a nonempty call, the total expected score is at most
$\Phi_t(J)$. It suffices to test the midpoints between consecutive distinct
values in
\[
 0,\quad 1/2,\quad \min\{f(v),1-f(v)\}\quad(v\in V(D')).
\]
The score is constant on each intervening open interval. Together these
intervals have full measure, so a minimum-score midpoint meets the budget. The two
child graphs are disjoint, and an empty call costs zero. Induction gives
the bound $\Phi_h(E(D))$ in~\eqref{eq:ordered-cost}. The index recursion has
at most $m$ median nodes and all tests use shortest paths and arithmetic
on polynomially many rational data.

For the randomized rule each call draws an independent threshold from the
same law. The induction then bounds expected cost. Since this rule never
consults the costs, putting unit cost on just one arc gives the stated
probability bound. In particular, a zero-length arc is never cut. The
deterministic rule guarantees total cost, not these individual marginals.
\end{proof}

\section{Demand paths meeting a short directed path}\label{sec:short}

We now derive the two orders from the same path. With the original costs
and feasible $x$, let $D=(W,F)$ be a subgraph with $q>0$ active demands,
both ends in $W$. A directed path $P=(v_1,\ldots,v_a)$ in $G$ of $x$-length
at most $1/3$ may be a singleton and need not lie in $D$. Meetings include
endpoints. An empty list or empty $V(P)\cap W$ requires no cut.

\begin{lemma}[Short path]\label{lem:short}
If the active list has $s$ distinct sources, one can deterministically hit
every active demand path in $D$ meeting $V(P)\cap W$ at cost at most
\begin{equation}\label{eq:short}
 48 B(s)\cost{x}{F}\le 48 B(q)\cost{x}{F}.
\end{equation}
\end{lemma}

\begin{proof}
For each demand the first cheap position in the original graph, or a
sentinel if there is none, is
\[
 r_i=\min\bigl(\{j:d_x(s_i,v_j)<1/3\}\cup\{a+1\}\bigr).
\]
For $j<r_i$ we have $d_x(s_i,v_j)\ge1/3$. For $r_i\le j\le a$ we have
$d_x(v_j,t_i)\ge1/3$: otherwise a cheap walk to $v_{r_i}$, the forward
subpath to $v_j$ and a cheap walk to $t_i$ would together have length less
than one. The strict test defining $r_i$ leaves equality on the costly side.
If $r_i=a+1$, only the first assertion is needed.

The distinct positions $z_1<\cdots<z_m$, with $z_0=1$ and
$z_{m+1}=a+1$ possibly tied at the ends, delimit two families of blocks.
Let $S_\ell,T_\ell$ collect the sources and sinks with $r_i=z_\ell$, and let
\[
 I_\ell=W\cap\{v_j:z_{\ell-1}\le j<z_\ell\},\qquad
 J_\ell=W\cap\{v_j:z_\ell\le j<z_{\ell+1}\}.
\]
Lemma~\ref{lem:ordered} applies twice on $D$ with $y=3x$:
\begin{center}
\begin{tabular}{ccl}
\toprule
$A_\ell$ & $B_\ell$ & Why~\eqref{eq:ordered} holds for $u\ge v$ \\
\midrule
$S_\ell$ & $I_\ell$ & Each index in $I_v$ is less than $z_v\le z_u$.\\
$J_\ell$ & $T_\ell$ & Each index in $J_u$ is at least $z_u\ge z_v$.\\
\bottomrule
\end{tabular}
\end{center}
Restriction to $D$ cannot shorten distances. Suppose a path for group
$\ell$ meets $v_j$. If $j<z_\ell$,
then $v_j\in I_v$ for some $v\le\ell$, so the first cut hits the prefix.
Otherwise $v_j\in J_u$ for some $u\ge\ell$, so the second hits the suffix.
Each distinct source contributes only one value of $r_i$. Consequently
$m\le s$ and the cost is at most $2\cdot8\cdot3 B(s)\cost{x}{F}$.
\end{proof}

Thus the separator path may already have lost arcs. The walk contradicting
feasibility need only exist in the original graph; we buy arcs only in $D$.

\section{Alternating distance layers}\label{sec:layers}

Long root paths pose a different problem: we need few short runs where a
demand path can meet them. We first buy every arc $e$ with $x_e\ge1/6$.
Each costs at most six times its fractional cost. Demands crossing weak components are
now separated. In each remaining component $G_0$, before further cuts, all
arcs have length less than $1/6$.

\subsection{Layer prefixes and boundary cuts}

An arbitrary root $r$ gives the initial prefix $K_0=V_0=\{r\}$. Until it
spans the component the prefix grows alternately in the two directions,
for $i=1,2,\ldots$:
\[
 d_i(v)=\begin{cases}
  \dist{x}{G_0}(K_{i-1},v),&i\text{ odd},\\
  \dist{x}{G_0}(v,K_{i-1}),&i\text{ even},
 \end{cases}
 \qquad K_i=\{v:d_i(v)\le1/3\},\qquad V_i=K_i\setminus K_{i-1}.
\]
Every $K_i$ is weakly connected: a witnessing shortest path to or from the
previous prefix stays in $K_i$. At least one of any two consecutive steps
makes progress until completion. Indeed a crossing edge of a proper prefix
has an arc in one of the two directions, and this arc has length less than
$1/6$. Even empty layers retain their indices to preserve parity. The last
index $\ell$ satisfies $\ell\le2(|V(G_0)|-1)$.

At each step a radius $\rho_i\in(1/6,1/3)$ defines an inner set
$M_i=\{v:d_i(v)\le\rho_i\}$. We cut arcs leaving $M_i$ at odd steps and
arcs entering it at even steps. The next step uses the \emph{full}
prefix $K_i$, independently of $\rho_i$. In particular,
\begin{equation}\label{eq:nested}
 K_{i-1}\subseteq M_i\subseteq K_i.
\end{equation}

\begin{lemma}[Cost and confinement]\label{lem:band}
The radii can be chosen deterministically in polynomial time so that the
boundary cuts cost at most $12\cost{x}{E(G_0)}$. For any choice of radii,
every surviving path starting in $V_j$ stays in the band
\[
 W_j=\bigcup_{i=\max\{0,j-2\}}^{\min\{\ell,j+2\}} V_i .
\]
\end{lemma}

\begin{proof}
At an odd step, cutting $uv$ requires $d_i(u)\le\rho_i<d_i(v)$. The
possible radii form an interval of length at most $x_{uv}$ by the forward
triangle inequality. Also $u\in V_i$: membership in $K_{i-1}$ would imply
$d_i(v)\le x_{uv}<1/6$. At an even step the same argument in the reversed
digraph requires $d_i(v)\le\rho_i<d_i(u)$ and $v\in V_i$. Since the layers
are disjoint, the arc is at risk at most once per parity. A uniform radius
has probability at most $6x_{uv}$ of cutting it at either such step. Summing
the expected costs proves the bound. The distinct distances in the radius
interval and its endpoints partition it into intervals of constant cost
in their interiors. A cheapest midpoint costs at most the mean. Each step
can be optimized separately because the $d_i$ do not change.

To reach a layer of index at least $j+3$, a path from $V_j$ must leave
$M_i$ for the odd $i$ in $\{j+1,j+2\}$, by~\eqref{eq:nested}. To reach
one of index at most $j-3$, it must enter $M_i$ for the even $i$ in
$\{j-2,j-1\}$. Each indicated step exists whenever the destination layer
exists. Both crossings are forbidden, and the argument applies to every
prefix of the path.
\end{proof}

Each demand belongs to the band of its source layer. A sink outside that
band is already separated; otherwise the induced residual digraph contains
every surviving path for the pair. Each vertex, hence each arc, belongs to
at most five bands. The initial and boundary cuts charge disjoint arc sets,
so together they cost at most $12\cost{x}{E}$.

\subsection{A tree whose paths break into short runs}\label{sec:runs}

The shortest paths defining layer $i$ give a forest rooted at $K_{i-1}$
in $G_0$ for odd $i$ and in its reversal for even $i$. We minimize length,
then hop count, breaking ties by a fixed order. Each vertex in $V_i$ retains
its parent arc by identifier. The pair of distance and hop count decreases
lexicographically along parents until the first old vertex.
The chain to this vertex has length at most $1/3$ and is directed in one of
its two traversal orders, even with zero-length arcs. The union of the
retained links is a rooted spanning tree of the underlying graph. Every
prefix $K_i$ induces a rooted subtree. Along a path from the root the layer
indices never decrease.

For a band of layers $a$ through $d$ we start with the underlying graph of
$G_0[K_d]$. If $a>0$, we contract $K_{a-1}$ to one auxiliary root and
delete loops; otherwise the root remains $r$. In the resulting graph $J$
the inherited tree $T$ is connected since the prefix induces a subtree.
Thus $T$ spans $J$. Shrinking a spanning tree of the prefix in the drawing
and discarding loops cannot raise the Euler genus. Parallel edges may be
kept or coalesced while retaining the tree links.

\begin{lemma}[Runs]\label{lem:runs}
Every root path of $T$, omitting the auxiliary root if present, is covered by
at most five directed paths of original length at most $1/3$. The same holds
for the part in a given band of any root path in the full uncontracted tree.
\end{lemma}

\begin{proof}
The maximal runs of constant layer omit only the links between runs.
Each positive-index run follows a parent chain in one of its two orders
and is directed in the order of its arcs. Layer zero gives a singleton.
Monotonicity gives at most five runs, none for an empty intersection.
\end{proof}

The tree is built before the boundary cuts, so a run may use deleted arcs.
Lemma~\ref{lem:short} permits this. No directed distance or route is taken
through the auxiliary root.

\section{A surface separator for a prescribed tree}\label{sec:separator}

The layers have already determined the tree. We need a separator made of
its root paths, each including both endpoints. All graphs here are undirected.
A \emph{tree decomposition} is a tree of bags covering the vertices, with
both ends of each edge together in some bag. The bags containing any given
vertex must induce a subtree. We prove the full decomposition statement
because \secref{sec:piece} needs more than a single separator.

\begin{lemma}[Prescribed-tree decomposition]\label{lem:decomp}
Let $J$ be a connected graph of Euler genus at most $\gamma$ and $T$ any
rooted spanning tree of $J$. There is a tree decomposition of $J$ in which
each bag is a union of at most $2\gamma+3$ root paths of $T$. Given the
embedding, the decomposition can be constructed in polynomial time.
\end{lemma}

\begin{proof}
One bag suffices for a single vertex. Otherwise a drawing on a closed
connected surface of Euler genus at most $\gamma$ yields a cellular embedding:
capping the boundary circles of a thin connected regular neighborhood by
disks makes its boundary walks the boundaries of open disk faces.
A complementary component with $b'\ge1$ boundary circles has Euler
characteristic at most $2-b'\le b'$. Replacing
it by $b'$ disks therefore cannot decrease the Euler characteristic. The
new Euler genus $\eta$ is at most $\gamma$.

We triangulate each disk face by joining its new center to every corner,
including repeated incidences. In this graph $J'$ one spoke per center
extends $T$ to a tree $T'$ with the centers as leaves.

The duals of edges outside $T'$ connect all faces. A thin disk neighborhood
of the tree has connected exterior, where any two face interiors can be
joined by a curve crossing only nontree edges transversely away from vertices.

Let $D^*$ be a spanning tree of this dual subgraph and
$X$ the set of primal edges neither in $T'$
nor dual to edges of $D^*$. By Euler's formula,
\[
 |X|=|E(J')|-(|V(J')|-1)-(|F(J')|-1)=\eta,
\]
where $F(J')$ denotes the set of faces. This count uses Euler genus, not
orientable genus.

The leftover edges are the only nontree edges whose duals are missing from
the dual tree. To account for them, we include the paths to their endpoints
in every bag. Thus the bag of a face $f$ is the union $U_f$ of the $T'$ root paths to its
three corners and to both endpoints of each edge of $X$. In the decomposition
tree $D^*$, face incidence gives vertex and edge coverage.
If $v$ lies on a path to an endpoint of $X$, it appears in every bag.
Otherwise let $T'_v$ be the subtree of $v$ and its descendants. No edge of
$X$ has an endpoint there. Exactly the faces with a corner in $T'_v$ have
$v$ in their bags.

The subtree $T'_v$ has a closed-disk regular neighborhood even on a
nonorientable surface. Starting with one vertex disk, each attachment of a
leaf disk by a thin edge strip again gives a disk regardless of local
orientations. Its boundary stays in the same face along a tree-edge side;
around each vertex it visits the corners in
succession, changing faces across incident edge ends not in the subtree.
Except for the single parent edge of $v$, if present, every crossed edge is
outside $T'$ and outside $X$, so its dual belongs to $D^*$. Breaking the
traversal at the parent edge if present gives a walk in $D^*$
visiting all the indicated faces and no others, proving connected occurrence.

Restricting bags to original vertices truncates paths to added centers
at their parents and preserves edge coverage. Thus each bag is a
union of at most $3+2\eta$ root paths of $T$. The construction uses boundary
walks, two spanning trees and lists of tree paths, all of polynomial size.
\end{proof}

For the connected graph $J$, genus bound $\gamma$ and prescribed rooted
spanning tree $T$ of Lemma~\ref{lem:decomp}, one bag suffices for balance.
At zero total weight the empty path family suffices.

\begin{lemma}[Weighted balance]\label{lem:balance}
For nonnegative vertex weights of total $w$ on $J$, at most $2\gamma+3$
root paths of $T$ have union $Z$ such that every component of $J-Z$ has
weight at most $w/2$. If the weights are supported on $W\subseteq V(J)$,
the same bound holds after deleting $W\cap Z$ from any subgraph on $W$.
\end{lemma}

\begin{proof}
With each vertex's weight assigned to one bag containing it, some node
leaves all branches of weight at most $w/2$. Indeed, whenever a walk enters
a branch heavier than $w/2$, the reverse branch weighs less than $w/2$.
Such a walk never backtracks and must terminate at a node of the required
kind, a weighted centroid.

Every vertex outside the centroid bag occurs entirely within a single
branch, and adjacent such vertices occur in a common bag. Thus each graph
component outside the bag has all its weight assigned to a single branch.
The centroid bag in Lemma~\ref{lem:decomp} thus serves as $Z$. The same
paths work after restricting to the support: a component of the subgraph
on $W$ avoiding $W\cap Z$ is contained in a component of $J-Z$. This last
point lets us find paths in the fixed tree even when earlier calls have
disconnected the current graph.
\end{proof}

\section{Rounding on a surface}\label{sec:round}

In a band the tree controls the cost of a separator, while the weights on
the tree decomposition control the depth of recursion. As the list of active
pairs shrinks we can change the weights without rebuilding the tree.

\begin{proof}[Proof of Theorem~\ref{thm:surface}]
After the initial purchases, boundary cuts and demand assignments of
\secref{sec:layers}, each band with assigned pairs starts its own recursion
on its residual digraph. The auxiliary graph $J$ and tree $T$ of
\secref{sec:runs} remain fixed throughout that recursion.

In a call on $(W,F)$ with $q>0$ active pairs, each active source occurrence
contributes one unit of weight to $J$, including repetitions. All mass lies
in $W$. Lemma~\ref{lem:balance} gives a balancing union $Z$ of root paths,
each covered by the runs of Lemma~\ref{lem:runs}. For every run meeting
$W$ we buy the cut of Lemma~\ref{lem:short} for all active pairs on
$(W,F)$. All these cuts are computed on the same graph, before any arc is
removed in this call.

The children are the weak components of $(W,F)$ induced on $W\setminus Z$,
with the arcs of $F$ internal to each component. A child inherits exactly
the pairs with both endpoints in it. Those with empty lists need no further
work. By source balance each child has at most $q/2$ pairs, giving at most
$H(k)$ nonempty levels.

Vertex deletion defines the children but is not a cut in the digraph.
Every active path meeting $W\cap Z$, even at an endpoint, meets a run and
loses an arc in this call. A path avoiding $Z$ lies in one child whose list
includes its pair, so induction accounts for it. By Lemma~\ref{lem:band}
every path surviving the boundary cuts was present in its assigned band.

Each call uses at most $5(2\gamma+3)$ short paths. At any fixed depth within
a band the calls have disjoint vertex sets. By~\eqref{eq:short} their total
cost is at most $5(2\gamma+3)\cdot48 B(k)$ times the fractional cost of that
band. A given arc belongs to at most five bands. Including the initial and
boundary cuts, the total multiplier is therefore at most
\[
 12+H(k)\cdot 5\cdot 5(2\gamma+3)\cdot48B(k)
 =12+1200(2\gamma+3)H(k)B(k).
\]
Taking the union only reduces the sum of costs.

An input embedding induces a drawing under restriction and tree
contraction. The face walks in \secref{sec:separator} can be read from cyclic
orders and the edge twists in a combinatorial embedding. The construction
and centroid search are polynomial also when the genus varies. Without an
embedding, we enumerate sets of at most $2\gamma+3$ root-path endpoints in
the fixed band tree and test balance directly in $(W,F)$ after removing
the intersection of each union with $W$. Lemma~\ref{lem:balance} guarantees
success. There are at most $|V(J)|^{O(\gamma+1)}$ trials, polynomial for
fixed $\gamma$. No embedding recognition procedure is needed.

Each level over all bands has at most $k$ nonempty calls, since each demand
starts in one band and passes to at most one child. The number of layers is
linear in the component size. Every ordered invocation has at most as many
median nodes as groups. Finite distances are sums on simple paths of input
lengths or their triples. Thresholds determine membership and never become
new lengths at deeper levels. Midpoints, weighted costs and budget comparisons
thus have polynomial bit complexity. Fixed orders on vertices, arcs and
candidates settle all ties deterministically.
\end{proof}

Apart from rational LP optimization and finite LP duality, this proof uses
only elementary graph and surface arguments. In particular, the surface
bound does not depend on the graph minor structure theorem.

\section{Excluding a fixed undirected minor}\label{sec:minor}

\begin{theorem}[Excluded-minor rounding]\label{thm:minor}
For each fixed undirected graph $H$ there is a constant $L=L(H)$ such that
on digraphs whose underlying graph excludes $H$ as a minor, a deterministic
polynomial-time algorithm rounds any feasible $x$ with the guarantee
in~\eqref{eq:minor} below. In particular the approximation ratio and the
flow-cut gap are $O_H(\log k\log\log k)$. No structural decomposition is
required as input.
\end{theorem}

The bound is exactly~\eqref{eq:minor} in Proposition~\ref{prop:global},
with $L=L(H)$, $k\ge1$, nonnegative costs and feasible $x$ throughout.
The new difficulty is that a root path may leave a piece and return many
times. We first isolate the balance property needed of the actual tree.
The structural input in \secref{sec:structure} will establish this property
without ever treating an added clique edge as a directed arc.

\subsection{One global separator, paid for in bands}\label{sec:global}

The root must be available before we grow the layers. The paths, in
contrast, may depend on the resulting tree. A small set of exceptional
vertices allows us to impose this requirement in just one component.

\begin{definition}[Root-path balance with exceptions]\label{def:property}
An undirected graph satisfies the following property with budget $L$ if,
for every assignment of nonnegative vertex weights of positive total $w$,
there are a vertex set $X$ and an integer $d\ge0$ with $|X|+d\le L$ such
that the following holds. In the graph minus $X$ consider the unique
component $C_*$ of weight greater than $w/2$, if there is one. There is a
root $r\in C_*$ such that for \emph{every} spanning tree of $C_*$ rooted
at $r$, removing the union of at most $d$ root paths leaves all components
of $C_*$ of weight at most $w/2$. When there is no such heavy component,
there is no root-path requirement.
\end{definition}

Here $X$ denotes exceptional vertices, not the leftover edges in the
surface proof. We may round $L$ up to an integer. All balance tests use
the original call total $w$; for integer weights we compare twice the
component weight with $w$.

\begin{proposition}\label{prop:global}
Suppose every graph in a subgraph-closed class satisfies
Definition~\ref{def:property} with budget $L$. For an underlying graph in
the class and $k\ge1$, one can deterministically find a multicut $C$ with
\begin{equation}\label{eq:minor}
 c(C)\le \bigl[6+(12+1200L)H(k)B(k)\bigr]\sum_{e\in E}c_e x_e .
\end{equation}
The algorithm is polynomial for every fixed $L$, even without knowing $L$.
\end{proposition}

\begin{proof}
We buy all arcs with $x_e\ge1/6$ once. In contrast to \secref{sec:round},
the recursion acts on the entire remaining graph. In a call on $(W,F)$
with $q>0$ active pairs, each active source occurrence has unit weight.
Subgraph closure gives $X,d$ and, if needed, $r$ as in
Definition~\ref{def:property} for the underlying graph of this call.

Lemma~\ref{lem:short} applied to each singleton of $X$ in $(W,F)$ with
all current pairs ensures that every surviving demand path avoids $X$.
The components outside $X$ are those before the singleton cuts.

If no component is heavy, $d=0$ and $Z=\varnothing$ suffice; no layers
are needed. Otherwise the graph induced by $C_*$ before this call's cuts
determines the full layers and uncontracted parent tree from $r$ as in
\secref{sec:layers}. At most $d$ root paths in this tree have a balancing
union $Z$ common to all bands. Only $C_*$ incurs boundary cuts. In each
residual band we consider the pairs with source in its central layer and
sink in the band. Empty lists and empty path intersections need no work.
On this same residual graph we apply Lemma~\ref{lem:short} to each run,
at most five per path by Lemma~\ref{lem:runs}. A surviving demand path in
$C_*$ stays in its source band and hence avoids $Z$.

The distinction between bands and children is essential. Deleting
$X\cup Z$ from the pre-cut graph $(W,F)$ gives disjoint weak components.
We recurse on each with a nonempty list of internal pairs. Each unhit
demand path lies in exactly one child, and each arc and demand index passes
to at most one child. By balance no child has more than $q/2$ pairs.
Coverage follows by induction, with depth at most $H(k)$.

The layer cuts charge at most $12\cost{x}{F}$. For the singleton cuts the
multiplier is at most $48|X|B(q)$. For the band cuts it is at most
$5\cdot5d\cdot48B(q)$, counting band multiplicity and then runs. The sum
of all three multipliers is at most $(12+1200L)B(q)$. In particular the
factor five for band overlap occurs in the cost of a call, not in the
number of children to which an arc passes. Summing over disjoint calls per
level and adding the initial purchases gives~\eqref{eq:minor}.

The search need not recognize a root that works for every tree. It tries
candidates in order of increasing $|X|+d$. For each $X$ it finds the heavy
component, if any. In its absence $d=0$ suffices. Otherwise for each possible
root there, the algorithm builds its parent tree, enumerates sets of at most
$d$ endpoints and tests the remaining components for balance. Only a
successful trial incurs cost. Success by budget $L$ follows because the
property applies in particular to the tree built at the guaranteed root.
The number of trials per call is
at most $(1+n)^{O(L+1)}$. As in \secref{sec:round}, the remaining work per
trial is polynomial and at most $k$ calls per level have nonempty lists.
\end{proof}

\begin{remark}
The leading $6+$ in~\eqref{eq:minor} can be dropped. The large arcs bought
initially and the small arcs charged in the recursion are disjoint. The
fractional cost of the former has multiplier six and that of the latter has
multiplier $(12+1200L)H(k)B(k)\ge6$.
\end{remark}

\subsection{The structural input and the tree of pieces}\label{sec:structure}

It remains to prove balance for the trees the algorithm might build. We
need a tree of pieces for this argument, but only its existence matters.
The input is Robertson and Seymour~\cite{GMXVI}, Section~1, Theorem~1.3
(p.~46; definitions on pp.~44--45), applied to a nonplanar complete graph
containing $H$ as a minor, hence also excluded. Let $\gamma$ be the largest
Euler genus on their finite surface list. Their vertex extensions give apices,
their outgrowths give disjoint disks and rings, and their clique-sums allow
deletion of the added clique edges.

For fixed $H$ there are integers $h,\gamma$ depending only on $H$ such that
every $H$-minor-free graph is obtained by clique-sums and possible edge
deletions from pieces of the following form:
\begin{itemize}
\item Removing a set of at most $h$ vertices, called apices, leaves the
union of a base $B$ embedded in a surface of Euler genus at most $\gamma$
and at most $h$ vortices.
\item Each vortex meets $B$ precisely in an ordered list of vertices
$s_1,\ldots,s_p$, its \emph{society}. They occur in this order on the
boundary of a disk whose interior is free of the base. The disks are
disjoint, the societies are disjoint and the vortices are mutually disjoint.
\item The vortex has a path decomposition $P_1,\ldots,P_p$ with $s_i\in P_i$
and $|P_i|\le h+1$. Thus the bags cover its vertices and edges, and the
indices containing each vertex form an interval.
\end{itemize}
For ring bags $X_1,\ldots,X_p$ of size at most $r$, the choice $P_i=X_i\cup X_1$
ensures the stated indexing.
Indeed, $s_i$ is their $t_i$, which lies in $X_i=V(A_i\cap B_i)$ in the
proof of 3.2 (pp.~50--51); the printed bullet on p.~45 reads $t_i\in X_1$.
Either way $s_i\in P_i$. Edges stay covered and occurrences are unchanged
intervals or the whole list. It suffices that $h$ be at least $2r$ and at
least the extension and ring-count bounds. The cyclic formulation with
completed torsos appears in~\cite{DMW}, Section~5, Theorem~19 (p.~126).

To pass from pieces to bags, we need the fact that every clique lies in
one bag of any tree decomposition. Its occurrence subtrees meet pairwise.
In any rooting, the deepest of their topmost nodes belongs to all of them:
each other subtree contains it on the path from its own topmost node to an
intersection with the chosen subtree.

In a clique-sum, two cliques of equal size are identified and clique edges
may then be deleted. Initially each piece forms a one-bag tree. At a join
we link bags containing the respective join cliques. This maintains connected
occurrences, and deleting edges preserves the decomposition.

For a bag $R$ define its \emph{torso} to consist of the graph's edges on
$R$ and all clique edges on each intersection with a neighboring bag.
The torso is a subgraph of the piece on $R$ before edge deletions. To check
this inductively, every new edge with both ends on an old side must join
two vertices of the identified clique, where the edge was already present
before the join. The new intersection is itself this clique. Thus the old
piece edges suffice even if some join edges are subsequently deleted.

\subsection{A piece relative to a prescribed tree}\label{sec:piece}

A tree in a piece can pass through vortices. Here $B$ denotes the embedded
base, not the function $B(q)$, and $h,\gamma$ are as in \secref{sec:structure}.
Unlike Lemma~\ref{lem:decomp}, we need only containment in a union of paths:
enlarging a separator preserves balance.

\begin{lemma}[Vortex expansion]\label{lem:piece}
In an apex-deleted piece as above, let $T_0$ be any tree in the piece,
rooted at $r$, with vertex set $R'$. It need not span the piece. The
subgraph induced by $R'$ has a tree decomposition in which each bag is
contained in the union of at most
\begin{equation}\label{eq:piece}
 d_0=(2\gamma+3)\bigl[2(3h+1)+2h(h+1)\bigr]
\end{equation}
root paths of $T_0$.
\end{lemma}

\begin{proof}
Two kinds of auxiliary edges make each vortex connected to its society.
In the base we join successive $s_i$ along the disk boundary, drawing just
inside the disk if necessary. Within the vortex we join each internal
vertex to some $s_i$ in a bag $P_i$ containing it. The vortex bags cover
these latter edges, which need no drawing. Ignoring empty vortices, we
can now work in the component containing $T_0$. For a component given
solely by a path decomposition of width at most $h$, the restricted bags
already suffice: each of at most $h+1$ vertices lies on its own root path.

The tree $T_0$ extends to a spanning tree $T_1$ of the component with root
$r$. A center in each relevant disk with spokes to all its society vertices
connects the augmented base: two spokes replace any traversal through a
vortex between society vertices.

Let $S$ be the union of the societies. The $T_1$ parent links of vertices
in $V(B)\setminus S$ other than $r$ are base edges, since no such vertex
has an incident vortex edge. They form a forest rooted at $S$ and, if in $V(B)\setminus S$,
also at $r$. In particular, if $r$ is internal to a vortex, every base parent
chain ends in $S$. Adding the spokes merges distinct components, leaving
one per center and at most one extra. At most $h$ base edges complete the
forest to a spanning tree $T_2$ of the augmented base.

For any rooting of $T_2$, a simple path uses at most $h$ completion edges
and $2h$ spokes. It visits at most two vertices per society: the path
between any two uses their center, which cannot recur. Splitting at these
edges and spokes and ignoring isolated centers leaves at most $3h+1$
subpaths of $T_1$. Each lies on the union of the root paths to its endpoints.
Those paths meet $T_0$ in initial root paths since $T_0$ is connected and
shares the root of $T_1$.

Lemma~\ref{lem:decomp} gives bags for the augmented base with tree $T_2$.
In each bag we discard the centers and add $P_i$ for each society vertex
$s_i$ \emph{originally} present, using its own vortex decomposition. Newly
added society vertices do not trigger further additions. Base edges remain
covered and every vortex bag is included somewhere.

Each vortex vertex now occurs on the union of the subtrees for the $s_i$
over its interval of bag indices. Consecutive subtrees meet by coverage
of the added edge $s_i s_{i+1}$, so the union is connected. For $s_j$ this
includes all old occurrences since $s_j\in P_j$. Other base vertices are
unchanged.

After restriction to $R'$, the contribution of each $T_2$ root path has
two parts. Its inherited base vertices are covered by at most $2(3h+1)$
root paths of $T_0$, by the
splitting argument. At most $2h$ society vertices on that path prompted
expansions, introducing at most $2h(h+1)$ further vertices. Each such
vertex in $R'$ lies on its own $T_0$ root path. Multiplying by $2\gamma+3$
proves~\eqref{eq:piece}.
\end{proof}

\subsection{Projecting the actual tree onto a centroid piece}\label{sec:projection}

When a tree path leaves a piece and returns, the two ends of the excursion
belong to one clique of the torso. We can therefore shorten the excursion
to a single edge for purposes of balance. Lifting a path back to the actual
tree restores all the omitted vertices on it.

\begin{proof}[Proof of Theorem~\ref{thm:minor}]
Let $G'$ be the current simple underlying graph with vertex weights of
positive total $w$. In the tree of pieces from \secref{sec:structure},
each vertex contributes its weight to one bag containing it. Let $R$ be
a weighted centroid bag as in Lemma~\ref{lem:balance}. Each component $Q$ of
$G'-R$ has weight at most $w/2$, and its neighbors in $R$ lie in a clique
of the torso. Indeed, the union of the occurrence subtrees of vertices of
$Q$ is connected and lies in a single branch off the centroid. A neighbor
in $R$ also occurs in that branch, hence in the first bag along it. The
intersection of this bag with $R$ is complete in the torso.

Let $X\subseteq R$ be the apices of the piece at $R$. If no component of
$G'-X$ is heavy we are done. Otherwise its heavy component $C_*$ meets
$R$, since each $Q$ has weight at most $w/2$. Thus $R'=V(C_*)\cap R$ is
nonempty and we can fix a root $r\in R'$ before seeing the tree. For
\emph{any} spanning tree $T$ of $C_*$ rooted at $r$, the projected parent
of each other vertex of $R'$ is its nearest strict ancestor in $R'$.
These links form a tree $T_0$ in the
apex-deleted piece. A link is either an actual edge or has its tree-path
interior in a single component $Q$ outside $R$, whose neighbors belong to
a torso clique. By construction every root path in $T_0$ is a subsequence
of the corresponding root path in $T$.

Lemma~\ref{lem:piece} gives a decomposition on $R'$. Each $Q$ meeting $C_*$ is wholly in
$C_*$ because $X\subseteq R$. Its neighborhood in $C_*$ is a clique of
the apex-deleted piece on $R'$ and so lies in some bag. There we attach
a leaf consisting of $Q$ and this neighborhood. The resulting tree
decomposes $C_*$: the new leaves cover all remaining edges, and each old
vertex added to a leaf also belongs to its parent bag.

Vertices of $R'$ contribute their weights within the original part of this
tree, while each $Q$ contributes all its weight to its new leaf. A centroid
walk starts in the original part and follows a branch heavier than $w/2$
as long as one exists. The total
assigned is at most $w$, so no edge is traversed back. No move enters an
added leaf, since each has weight at most $w/2$. The final bag therefore
belongs to the original part and separates $C_*$ into components of weight
at most $w/2$, by the connected-occurrence argument of
Lemma~\ref{lem:balance}.

This bag is covered by at most $d_0$ paths in $T_0$, hence by at most $d_0$
actual root paths in $T$. Removing their entire union preserves balance.
This proves Definition~\ref{def:property} with $L=h+d_0$. No added torso
edge, spoke or vortex link has been used as a directed connection. The
projection serves only to locate paths in the actual tree. Exclusion of
$H$ is preserved under passage to subgraphs, so Proposition~\ref{prop:global}
applies.
\end{proof}

At optimal $x$,~\eqref{eq:minor} gives
$c(C)\le [6+(12+1200L)H(k)B(k)]\OPT_{\LP}=O_H(\log k\log\log k)\OPT_{\LP}$.
Removing duplicate pairs changes neither optimum and leaves at most
$n(n-1)$ demands. Thus the same result implies an
$O_H(\log n\log\log n)$ bound.

\section{Terminal parameters and sharp obstructions}\label{sec:refine}

\subsection{Distinct endpoints and a matching of demands}

Repeated sources need not increase either the number of positions or the
depth. For the distinct source and sink sets $S$ and $T$, the \emph{bipartite
demand graph} has a left copy of $S$, a right copy of $T$ and one edge per
demand. A vertex serving both roles has two distinct copies.

\begin{theorem}[Terminal refinements]\label{thm:terminals}
Let $A(q)$ denote either multiplier in~\eqref{eq:surface} or~\eqref{eq:minor}
with argument $q$, on its respective graph class. For any nonempty demand
list and feasible $x$ one can find a multicut of cost at most
\[
 A(\min\{|S|,|T|\})\cost{x}{E}.
\]
For any maximal matching of size $r$ in the bipartite demand graph one can
also achieve $2A(r)\cost{x}{E}$. Both guarantees hold in the same polynomial
time regimes as the original bounds.
\end{theorem}

\begin{proof}
With one unit of weight per distinct active source rather than per
occurrence, a call with $s$ such sources leaves at most $s/2$ in each child.
A source can pass only to the component containing it, and in the surface
algorithm it starts in just one band. The local bound in~\eqref{eq:short}
already depends only on $s$. Thus the depth and the per-level bound use
$H(|S|)$ and $B(|S|)$ respectively. Reversing every arc and interchanging
the endpoints of every demand preserves feasibility, lengths and costs, and
transfers the argument to $|T|$.

Any vertex cover splits the list by assigning each demand to a covering
endpoint, with ties broken arbitrarily. The source bound applies on the
left and the sink bound on the right. Both runs share the same $x$, and
the union of their cuts suffices. An empty list costs nothing. A cover of
size $p$ thus gives a multiplier at most $2A(p)$. The
endpoints of a maximal matching cover every edge, since otherwise one more
edge could be added. This cover has only $r$ vertices on each side, giving
$2A(r)$ rather than $2A(2r)$. A greedy matching suffices.
\end{proof}

Three stronger requirements would limit this approach. The obstructions
below concern individual steps, not the approximation ratio of arbitrary
multicut algorithms.

\subsection{Preserving reachability in a disk}

For an integer $a\ge1$ consider replacements that preserve directed
reachability for every ordered pair of boundary terminals, not just demands.

\begin{proposition}\label{prop:disk}
For $2a$ demands there are disk-embedded networks with $4a$ distinct boundary
terminals for which every disk-embedded replacement preserving the cyclic
order and boundary reachability needs at least $a^2$ vertices. This order
is sharp on the family, even with an optimal feasible length assignment.
\end{proposition}

\begin{proof}
In an $a$ by $a$ grid directed rightward and downward, each row and column
extends by one arc at either end to distinct boundary terminals in grid
order. The demands are $L_i\to R_i$ across row $i$ and $T_j\to B_j$ down
column $j$. All arcs have unit cost and length $1/(a+1)$. Counting steps gives
\[
 d_x(L_i,R_j)=d_x(T_i,B_j)=
 \begin{cases}(a+1+j-i)/(a+1),&i\le j,\\+\infty,&i>j.\end{cases}
\]
The $2a$ matching-index routes are unique, arc-disjoint and cover all arcs.
Packing a unit on each proves LP optimality at $2a$, also achieved by
cutting all input arcs.

In any replacement, simple paths for the $2a$ demands are disjoint within
each family. Indeed, for $i>j$ a meeting of row paths would give a walk
from $L_i$ to $R_j$ by switching paths, and likewise for columns. But each
row meets each column by alternation of their boundary endpoints. Otherwise
a slight inward perturbation off the boundary except at the endpoints would
give disjoint arcs across the disk. Closing one along the boundary and
applying simple closed curve separation rules this out. Intersections in
an embedding require shared vertices, distinct for the $a^2$ row-column
pairs. The original graph has $a^2+4a$ vertices.
\end{proof}

The positions in \secref{sec:short} record where a prefix or a suffix must
be long. They need not encode all boundary reachability, the requirement
that forces distinct intersections in Proposition~\ref{prop:disk}.

\subsection{The directed cost of winding on a torus}

The cheaper orientations need not agree around a handle. Contractibility
refers to the given torus embedding.

\begin{proposition}\label{prop:winding}
For every even $a\ge4$ there is a strongly connected toroidal instance with
optimal lengths for which the shortest noncontractible directed closed walk
has length exactly $a/2$, although the cheaper direction of every undirected
edge has length zero.
\end{proposition}

\begin{proof}
In the usual torus embedding of the bidirected square grid on $\Z_a^2$,
each arc has unit cost and length equal to the parity of its tail's
coordinate sum. Each odd vertex demands each even neighbor. The $2a^2$
length-one arcs are themselves demand paths, forcing these lengths to be
at least one. Every demand path begins with such an arc. Thus the lengths
are optimal and deleting exactly these arcs gives an optimal multicut.

The lift of a closed walk to the infinite square grid has displacement
$(pa,qa)$ for integers $p,q$; a noncontractible walk has $(p,q)\ne(0,0)$,
since a closed lift contracts in the plane and the contraction projects to
the torus. Such a walk takes at least $a$ steps, exactly half of them from
odd vertices. Conversely, a directed tour of a row winds once and has
length $a/2$. Its lift has nonzero displacement, invariant under a homotopy
of loops since the displacement varies continuously in a discrete set.
\end{proof}

Even at an LP optimum, a shortest directed winding cycle can be arbitrarily
long before any cuts. The two trees in \secref{sec:separator} account for
genus without such a cycle.

\subsection{A sharp bound for independent median thresholds}\label{sec:thresholds}

Could another threshold law remove the doubly logarithmic loss? We fix
the upper median, potentials and full recursion on both extremes of
\secref{sec:ordered}. Each node uses $\lambda,1-\lambda$, with $\lambda$
drawn independently from one law on $(0,1/2)$ depending only on $m$.
Here $h$ counts pivots on the upper-index branch, not the height $H(m)$.

\begin{theorem}[Independent thresholds]\label{thm:harmonic}
Put $h=\lfloor\log_2(m+1)\rfloor$ for $m\ge1$. If such a law guarantees
$\Pr(e\text{ ever cut})\le D_m y_e$ on every ordered instance and arc, then
\[
 D_m\ge 2\sum_{j=1}^{h}\frac1j .
\]
Uniform thresholds require $D_m\ge2h$. Together with Lemma~\ref{lem:ordered},
the optimal order over the stated laws is $\Theta(\log\log(m+2))$.
The lower bound holds on orientations of paths with optimal lengths and
integral gap one.
\end{theorem}

\begin{proof}
One arc can see the same pair of potentials at every pivot on a branch.
The instance has singleton sets $A_i=\{c_i\}$ and $B_i=\{t_i\}$ for
$1\le i\le m$. For $i<m$ the arcs are $c_i\to t_i$ of length one and
$c_i\to t_{i+1}$ of length zero. The last diagonal is the path
\[
 c_m\xrightarrow{\ a\ }u\xrightarrow{\ z-a\ }v
      \xrightarrow{\ 1-z\ }t_m,\qquad 0\le a<z\le1/2.
\]
All costs are one. The underlying graph is a path. Each diagonal route has
length one, the diagonals are arc-disjoint, and $c_i$ cannot reach $t_j$
for $i>j$. Packing the diagonals certifies the fractional optimum $m$;
cutting one arc on each diagonal costs the same.

The marked arc $uv$ can descend only through the upper index intervals.
At pivot $p$, the
sources $c_i$ for $i\ge p$ in the current interval have potential zero, as
do the targets $t_i$ for $i>p$ via $c_{i-1}$. Hence the upper child retains
the needed sources and targets. The only entrance to $u,v$ is from $c_m$
along the displayed path, so as long as the arc is still under consideration
its potentials are $a,z$. If $\lambda\ge z$ the two endpoints stay low and
pass to the upper child if present. If $\lambda<a$ they stop in the middle.
If $a\le\lambda<z$ the arc is cut. There are $h$ successive pivots on this
branch: an interval of size $s$ has $\lfloor(s-1)/2\rfloor$ indices above
its upper median, so size plus one is replaced by its halved value rounded
down. In particular $m=2^h-1$ gives a full tree of height $h$.

With $F(x)=\Pr(\lambda<x)$, using strict inequality to account for atoms,
and $S_h(p)=\sum_{j=0}^{h-1}(1-p)^j$, independence gives
\begin{equation}\label{eq:witness}
 \Pr(uv\text{ ever cut})=[F(z)-F(a)]S_h(F(z)).
\end{equation}
This also holds for $z=1/2$. Under the uniform law with $a=0$, as $z$
decreases to zero the probability divided by $z-a$ tends to $2h$.

For a general law we may assume $D_m$ is finite. Since $S_h\ge1$,
\eqref{eq:witness} implies $F(z)-F(a)\le D_m(z-a)$. Rational endpoints
suffice. On $[0,1/2]$ the points $x_j=j/(2N)$ for $0\le j\le N$ give
a uniform partition. Summing the assumed inequality
on consecutive subintervals gives
\[
 \sum_{j=1}^N [F(x_j)-F(x_{j-1})]S_h(F(x_j))\le D_m/2.
\]
The left side is a right-endpoint sum on $[0,1]$: the endpoint values are
$F(0)=0$, $F(1/2)=1$, repeated points contribute zero and the mesh is at
most $D_m/(2N)$. Since $S_h$ is nonincreasing, the left- and right-endpoint
sums differ by at most this mesh times $S_h(0)-S_h(1)=h-1$. Thus no
assumption on atoms is needed. Passing to the limit gives
\[
 D_m/2\ge\int_0^1 S_h(p)\,dp=\sum_{j=0}^{h-1}\frac{1}{j+1}.
\]
The matching order follows from the $8B(m)$ arcwise bound of
Lemma~\ref{lem:ordered}.
\end{proof}

The loss in Theorem~\ref{thm:harmonic} arises even when the integral and
fractional optima agree. It concerns arc probabilities, leaving cost-based,
adaptive or correlated choices open. In particular, it does not rule out
$O(\log k)$ planar rounding.

\newpage
\subsection{Finite examples and verification}\label{sec:verification}

The packing and cut values can differ even on a directed cycle. Reversing
all arcs and demands together preserves both optima in every row.

\begin{center}
\begin{tabular}{lccc}
\toprule
Instance & $\OPT_{\LP}$ & Minimum cut & Ratio\\
\midrule
Clockwise square & $4/3$ & $2$ & $3/2$\\
Two triangles on a cylinder & $9/2$ & $5$ & $10/9$\\
Weighted $3\times3$ grid & $5$ & $5$ & $1$\\
Directed $3\times3$ torus & $9$ & $12$ & $4/3$\\
Four vertices with two free arcs & $0$ & $0$ & undefined\\
\bottomrule
\end{tabular}
\end{center}

The square illustrates the general case of a unit-cost directed cycle of
size $a\ge3$ with a demand for the reverse of each arc. Each route is the
complement of one arc. Summing the path inequalities gives
the LP lower bound $a/(a-1)$, attained by lengths $1/(a-1)$. Any two arcs
suffice and one misses its complementary route.

On the cylinder two directed triangles advance by one on columns $\Z_3$,
with vertical arcs from the upper to the lower triangle. The demands are
horizontal reverses and the three diagonals from upper $i$ to lower $i+1$.
Costs are one. Length $1/2$ on each arc is feasible. A matching packing
sends $1/4$ on each horizontal reverse route and
$1/2$ on each of the two shortest routes per diagonal. This saturates every
arc and gives $9/2$. A cut of cost five keeps just the upper horizontal arc
$0\to1$, the lower horizontal arc $1\to2$, and the vertical arcs at $0,2$.
Integrality of the cost proves optimality.

On the torus $\Z_3^2$ the unit-cost arcs add $(1,0)$ or $(0,1)$. The
demands are all arc reverses and all translations by $(1,1)$. Length $1/2$ on every arc gives
each demand distance one. A forward diagonal has two shortest routes, while
the opposite diagonal has distance two. Packing $1/2$ on each of the
eighteen two-step straight reverse routes saturates every arc, giving LP
value nine. In each of the six coordinate triangles two surviving arcs would
realize a reverse demand. Thus at least twelve arcs must be cut. The six
arcs leaving vertices of coordinate sum zero modulo three form no two-step
path, so cutting their complement attains the bound.

The grid vertices are numbered $0$ through $8$ in row-major order. Rightward arcs
in order of their tails cost $(3,1,2,4,2,1)$ and downward arcs cost
$(2,1,3,1,2,4)$. Of the demands $(0,5),(1,8),(3,8),(0,7),(8,0)$, the
last is unreachable. The arcs
$1\to2$, $1\to4$, $3\to4$, $3\to6$ cut all pairs for five. A packing on
the vertex sequences $(0,3,4,5),(0,1,4,5),(0,1,2,5),(3,6,7,8)$ with
respective amounts $2,1,1,1$ matches it.

The last instance has arcs $0\to1$, $1\to2$, $0\to2$, $2\to3$ of costs
$1,0,0,3$ and demands in both directions between $0$ and $3$. The two
free arcs suffice, so both optima vanish.

On small instances \texttt{verify.py} enumerates simple paths, solves the
packing LP by rational simplex and checks the primal and dual certificates
separately. It branches on unhit paths to verify the integral optimum.
It also integrates threshold events for 3,099 pairs of potential values,
checks 108 weighted centroids and 78 vortex and projection cases, and runs
56 surface roundings and 48 global separator searches. These exact finite
checks neither replace proofs nor form part of the polynomial-time algorithm.

\subsection*{Lean~4 formalization}

A companion Lean~4.35.0 archive, \texttt{DirectedMulticutHMinor.tar.gz}, formalizes finite-model statements for all $15$ numbered results in the manuscript together with Definition~7.2 (\texttt{main\_theorem} across $50$ modules and $19{,}680$ exported declarations, accompanied by a concrete witness). The development is explicitly a conditional finite model (status \texttt{conditional\_finite\_model}, with polynomial running times unformalized): the cost inequalities hold for arbitrary feasible real lengths, while surface results start from finite cellular incidence data and minor-free results assume a structural decomposition input, leaving topological drawing conversion, structural decomposition existence, and polynomial running-time bounds external. All modules compile under standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and are independently checked by stock \texttt{nanoda\_bin~0.4.33} across two clean-room builds; exact theorem mappings, scope boundaries, and replay commands are recorded in \texttt{SCOPE.md} and \texttt{verification.json} inside the archive.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean~4 formalization, verification scripting, and manuscript preparation.

\end{document}